%% file: cofactor.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Small cofactors in Chowla sums over polynomial values},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Z}{\mathbb Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cE}{\mathcal E}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\cU}{\mathcal U}
\newcommand{\ee}{\mathbf e}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ii}{\mathrm i}
\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Small cofactors in Chowla sums\\[3pt]
over polynomial values\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $p_j$ be the $j$th largest prime factor of a polynomial
value, with multiplicity, and let $d_j$ be the cofactor after
removal of the first $j$ primes. For a fixed irreducible
polynomial in $\Z[T]$ of positive degree and positive leading
coefficient we reduce the mean of the Liouville or M\"obius
function to sums with the sign on $d_j$ and
$p_j^{a_j}<d_j<p_j^{b_j}$. It suffices to treat the fixed
ranks in any set on which $\sum_j(b_j-a_j)$ diverges,
where $0\le a_j<b_j\le1$. For example one can take
$b_j=1/(j\log(2j))$ and $a_j=b_j/2$ for $j\ge2$.
A maximal inequality up to the last available rank gives
a version for several polynomials of arbitrary degree.

For an irreducible quadratic and $X<n\le2X$ we can also
require that every prime factor be below $X^{1-\kappa}$ and
that no divisor lie between $X^{1-\kappa/2}$ and $X^{1+\kappa/2}$
for some $\kappa>0$ depending on the precision. The proof inverts
a smooth size restriction under Dirichlet convolution. Two
correction terms suffice at every depth $J\ge3$ of a
Heath-Brown identity.
The cancellation of the resulting cofactor sums remains open.
\end{abstract}

\tableofcontents
\clearpage
\input{question}
\input{ranks}
\input{process}
\input{lists}
\input{inverse}
\input{localization}
\input{positive}
\input{matrices}
\input{arithmetic}
\input{bilinear}
\input{tails}
\input{references}

\end{document}

%% file: question.tex
\section{How small can one make the argument of the sign?}\label{sec:question}

Consider the sum of $\lambda(n^2+1)$ for $X<n\le2X$,
where $\lambda(m)=(-1)^{\Omega(m)}$ counts prime factors with
multiplicity in the exponent. If
\[
             n^2+1=d p_1\cdots p_j,\qquad
                  p_1>\dots>p_j>d,
\]
with each $p_i$ prime, then the sign is $(-1)^j\lambda(d)$.
For example
\[
                 9221^2+1=2\cdot389\cdot373\cdot293.
\]
At rank three the logarithm of the remaining factor is about
$0.122$ times the logarithm of the last prime. At rank two the
remaining factor $586$ exceeds the last prime $373$.

There are two difficulties in using such a gap. A given rank
may miss most values. Even when the gap occurs, the sign
of $d$ may be biased by the primality of the larger factors.
We address the first difficulty, including the effect of
an arbitrary weight on $n$. We also show how to discard whole
regions of prime sizes in the quadratic problem. For the second
difficulty we are left with sums in which $d$ can be smaller
than every $p_i$ raised to a power tending to zero with $j$.

\subsect{Any infinite set of ranks}
Let $P\in\Z[T]$ be nonconstant with positive leading coefficient
and no repeated factor over $\mathbb Q$. We take
$f=\lambda$ or $\mu$, where $\mu$ is the M\"obius function.
We write
\[
 L=\log X,\quad \ell=\log L,\qquad I\subset[X,2X]
\]
for an interval, and take $X$ large enough that $P$ is positive
on this dyad. All logarithms are natural. Constants may
depend on the fixed polynomials and tests. Put
\begin{equation}\label{eq:basic}
 \mathcal S_j(I,H)=
   \sum_{n\in I}\,
   \sum_{\substack{d\,p_1\cdots p_j=P(n)\\ p_1\ge\dots\ge p_j\ \mathrm{prime}}}
       f(d)\,H\left(\frac{\log d}{L},
                  \frac{\log p_1}{L},\ldots,\frac{\log p_j}{L}\right).
\end{equation}
For $f=\mu$ the primes in \eqref{eq:basic} must be distinct.
There is just one ordering in either case. For a test supported
on $0<x<\min_i t_i$, where $(x,t_1,\ldots,t_j)$ are its arguments,
at most one term occurs per $n$. Every prime factor of $d$ is then
smaller than $p_j$.

Prescribe intervals $(a_j,b_j)$ with $0\le a_j<b_j\le1$.
Let $k$ count the irreducible factors of $P$ over $\mathbb Q$,
and let $\gamma_0$ be Euler's constant. Write
\[
  w_j=b_j^k-a_j^k,\qquad c_k=e^{-k\gamma_0}/k!,\qquad
  D_j(x,t)=\ind_{a_jt_j<x<b_jt_j}.
\]

\begin{thm}\label{th:all}
For every finite set $\cJ$ of positive integers of total weight
$W_{\cJ}=\sum_{j\in\cJ}w_j\ge1$ we have
\begin{equation}\label{eq:sparse}
  \sum_{n\in I}f(P(n))
       =\frac{1}{c_k W_{\cJ}}\sum_{j\in\cJ}(-1)^j\mathcal S_j(I,D_j)
                         +O_P(X/\sqrt{W_{\cJ}})
\end{equation}
for all $X\ge X_0(P,\cJ)$, uniformly in $I$ and the
intervals $(a_j,b_j)$.
\end{thm}

Suppose $P$ is irreducible, and choose any infinite sequence
$j_2<j_3<\cdots$. To prove $\sum_{n\le y}f(P(n))=o(y)$ it
suffices to prove $\mathcal S_{j_m}((X,2X],D_{j_m})=o(X)$
separately for each sufficiently large fixed $m$, with
\begin{equation}\label{eq:example}
           b_{j_m}=\frac1{m\log(2m)},\qquad a_{j_m}=b_{j_m}/2 .
\end{equation}
Indeed, choose a finite set of such ranks with total weight
as large as desired. Let $X$ tend to infinity first and then
let this weight tend to infinity. Dyadic summation gives the
claim, ignoring finitely many initial arguments. For general
$k$ take the $k$th root of the displayed upper endpoint and
again halve it for the lower endpoint. No uniformity in $m$
is required. Corollary~\ref{cor:joint} below also allows several
polynomials to use a common rank.

\subsect{Quadratic values with no divisor near the centre}
From here to the end of this section suppose
\begin{equation}\label{eq:quad}
       P(T)=AT^2+BT+C,\qquad A>0,\qquad \Delta=B^2-4AC
                     \text{ nonsquare}.
\end{equation}
Both signs of $\Delta$ and arbitrary content are allowed. Now $w_j=b_j-a_j$. For $C_1,\kappa>0$ define $\cU_j(C_1,\kappa)$ by the inequalities
\begin{equation}\label{eq:region}
 \begin{gathered}
    t_*=\min_i t_i>0,\qquad a_j t_*<x<b_j t_*,\qquad 0<x<\kappa/10,
         \qquad |\log t_*+j|<C_1\sqrt j,\\
    \max_i t_i<1-\kappa,\qquad
    |1-t_E|>\kappa\quad(E\subset [j]),\qquad
    |2-x-t_{[j]}|<\kappa/10,
 \end{gathered}
\end{equation}
where $[j]=\{1,\ldots,j\}$ and $t_E=\sum_{i\in E}t_i$.
For $(x,t)$ as in \eqref{eq:basic} these conditions keep
\emph{every divisor} of $P(n)$ outside
$[X^{1-\kappa/2},X^{1+\kappa/2}]$. Indeed a divisor also
uses at most $x$ units of logarithmic mass from $d$.

\begin{thm}\label{th:quad}
Fix $\tau>0$. There exist
$C_1,\kappa,M,K>0$ and an integer $J_0$ such that, for any
prescribed intervals as above, one can choose real functions
$H_j\in C^\infty_c(\cU_j(C_1,\kappa))$ for $j\ge J_0$,
with $\norm{H_j}_\infty\le M$, having the following property.
For every sufficiently large $X$, all the integers
\[
              J_0\le j\le \ell-C_0\sqrt{\ell\log\ell}
\]
outside a set of total weight at most $K$ satisfy, simultaneously
for every interval $I\subset[X,2X]$,
\begin{equation}\label{eq:quadapprox}
       \abs{w_j\sum_{n\in I} f(P(n))-\mathcal S_j(I,H_j)}\le\tau w_j X.
\end{equation}
Here $C_0$ is a sufficiently large absolute constant. In
\eqref{eq:quadapprox} require distinct primes for both signs.
\end{thm}

The tests are chosen before $X$. The exceptional ranks can
change with $X$. For fixed intervals of a common positive
length the number of exceptions is bounded. Even with
\eqref{eq:example} the total weight of the chosen sequence
diverges.

\begin{cor}\label{cor:boxes}
For \eqref{eq:quad} fix any set of ranks on which
$\sum_j (b_j-a_j)$ diverges. It suffices for
$\sum_{n\le y}f(P(n))=o(y)$ that, for all sufficiently large
fixed $j$ in this set, $\mathcal S_j((X,2X],\ind_{\mathcal B})=o(X)$
for each fixed box $\mathcal B$ with closure in
\[
 \left\{(x,t):0<\min_i t_i,\quad a_j\min_i t_i<x<b_j\min_i t_i,\quad
      \max_i t_i<1,\quad |1-t_E|>2x\ \ (E\subset [j])\right\},
\]
using distinct primes. Half-open boxes suffice.
\end{cor}

\begin{proof}
For fixed $\tau$ take finitely many such ranks above $J_0$
of total weight greater than $K$. Approximate each $H_j$
uniformly within $\tau w_j$ by a step function on finitely many
disjoint boxes. There is at most one term per integer, so
the total cost per rank is at most $(X+1)\tau w_j$. Apply
\eqref{eq:quadapprox} to one of the chosen ranks for which it
holds. First take the upper limit in $X$, then let $\tau$ tend
to zero.
\end{proof}

Conversely, suppose the absolute mean exceeds $\eta>\tau$ along
a sequence of dyads. Along this sequence the upper limit of
$|\mathcal S_j((X,2X],H_j)|/(w_j X)$ is at least $\eta-\tau$
for all fixed $j\ge J_0$ except a set of total weight at most
$K$. Otherwise a finite subset of greater weight would violate
\eqref{eq:quadapprox} for every sufficiently late dyad.

All lists in \eqref{eq:region} admit a partition into three
nonempty groups with sums in $(\kappa,1-\kappa)$ when $j\ge3$.
Merge the two smallest sums as long as there are at least four.
Their sum is at most half the total, hence below $1+\kappa$.
The subset condition puts it below $1-\kappa$. With three groups
left, the lower bounds follow by subtraction. In the numerical
example with $X=9175$ the three prime exponents are
approximately $0.654,0.649,0.623$. Each pair lies well above
one. Such a configuration can persist among the larger primes of
a long list. The reduction still requires cancellation under
several simultaneous primality conditions on the quotient.

\subsect{How the two restrictions arise}
The map from a rank to its ratio of logarithms has a useful
probabilistic model. On a logarithmic scale the gaps between
small prime factors are modelled by independent exponential
variables. Once the subsequent gaps are specified, the chance
of hitting the interval at a given rank factors into its
weight and a bounded function of these gaps. This is how
we keep the full weight of very short intervals. The resulting
fourth moment bound survives a sieve upper bound for complete
lists of small primes. The primes above the sieve range cause an unknown shift
of the rank. We can pay for every possible shift, even when it
depends on the entire list.

For the additional constraint in \eqref{eq:region}, let $S$
be a smooth restriction on the size of an integer $b$,
supported on $b<X^{1-\delta}$. We consider the Dirichlet inverse
of $S$. No prime larger than the cutoff can divide an integer
on which this inverse is nonzero. We show in
Theorem~\ref{th:inverse} that replacing $\mu$ by this inverse
in a quadratic sum costs $O_P(\delta X)$ for a fixed choice
of transition. The same holds for $\lambda$ upon convolving
with the indicator of squares. Although the inverse need not
be bounded, its second moment on quadratic values is bounded
at fixed $\delta$. This allows us to remove values with a
central divisor and to use the rank inequality. On taking out
$d_j$ we recover precisely the sign $f(d_j)$ up to a controlled
mean error. The analytic input in the comparison of the inverse
with $\mu$ is a bilinear estimate for quadratic roots.

\subsect{Earlier work}
Chowla's conjecture on polynomial values is quoted in
\cite[Conjecture~2, p.~349]{CFMRS}. For products of
nonproportional affine forms see the recent preprint of
Vojdanovski \cite[Theorem~1]{Vhex}. Our main interest is in
nonlinear irreducible factors. Borwein, Choi and Ganguli
\cite[Theorems~2.2 and 2.3]{BCG} give a Pell equation argument
for sign changes on quadratics. Ter\"av\"ainen
\cite[Theorem~2.3]{Ter} proves the occurrence of both signs
infinitely often for products of distinct translates of $n^2+1$.

Browning, Sofos and Ter\"av\"ainen \cite[Theorem~1.5]{BST}
treat almost all polynomials in families of coefficients.
Grimmelt, Merikoski, Pandey and Pascadi
\cite[Theorem~1.3]{GMPP} estimate the sum of $\mu(n^2+h)$
averaged over $h$ inside the absolute value. For a varying
constant term with an exceptional set of finite reciprocal sum
see \cite[Theorem~1.1]{Tr}. Here we keep all coefficients fixed.
Our earlier preprints give positive lower density of both
Liouville signs for irreducible quadratics
\cite[Theorem~1.1]{Quad}, cancellation on sets selected by
divisors \cite[Theorems~1.1--1.3]{Roots} and conditional
results for $n^2+b^2$ using ratios of Hecke $L$-functions
\cite[Theorems~1.1 and 1.2]{Offset}.

For the probabilistic description of prime factors see
Billingsley \cite{Bill}, Arratia, Barbour and Tavar\'e
\cite{ABT}, and Ford \cite{FPois,FShift}.
Bharadwaj and Rodgers \cite[Proposition~3 and Theorem~11]{BR}
study large prime factors of sequences with a level of
distribution, including polynomial values. For joint laws
in other settings see OpenAI on consecutive integers
\cite{OAI12} and on prime predecessors \cite{OpenAIPredecessors}.
For cofactor signs with prescribed prime factors at two
consecutive integers see \cite{Joint}. Our use of a Poisson
process is confined to the small primes.
For divisibility by these primes, Gorodetsky
\cite[Corollary~2.5]{Goro} proves a sharp total variation
estimate for the Kubilius model of polynomial values.
See also his discussion of earlier work of U\v{z}davinis and
Elliott in \cite[Section~1.2]{Goro}. For general samples
and prime multiplicities see Chen, Jaramillo and Yang
\cite[Theorem~1.5]{CJY}. We use a one-sided bound on
lists labelled by their polynomial. It lets us transfer a
maximal estimate while allowing an unknown shift of each list.
We need no limit law for the largest prime factor.

Sofos \cite[Theorem~1.1]{Sofos} studies moments of counts of
gaps between successive prime divisors on the double logarithmic
scale. For quantitative normal approximation see de la
Bret\`eche and Tenenbaum \cite[Theorem~1]{BT}. The size of one
prime compared with the product of all
smaller ones also occurs in the study of integers with dense
divisors, see Tenenbaum and Weingartner
\cite[Section~1]{TW}. Here we count hits of prescribed
intervals for that comparison, at specified ranks of polynomial
values. The weight in \eqref{eq:dual} allows these intervals
to shrink with the rank.

Our earlier three-factor reduction \cite[Theorems~1.1 and 1.2]{Bands}
has sharp cutoffs depending on $X$. It also allows deletions
based on the divisors of the product of the two signed factors.
Here the cutoffs can be at fixed powers of $X$ for any
given accuracy. Corollary~\ref{cor:three} gives the corresponding
linear combination of sums over three and five factors.
This trade of the number of factors for the sizes of the signed
ones follows from applying the identity of Heath-Brown
\cite{HBid} after inversion of the size restriction.

%% file: ranks.tex
\section{An inequality for prescribed ranks}\label{sec:ranks}

Let $P_1,\ldots,P_s$ be fixed nonconstant polynomials in
$\Z[T]$ with positive leading coefficients. Assume that their
product has no repeated factor over $\mathbb Q$. Write
$\kappa_i$ for the number of irreducible factors of $P_i$
over $\mathbb Q$, $\kappa_*=\min_i\kappa_i$, and
\begin{equation}\label{eq:jx}
        J_X=\lfloor\kappa_*\ell-C_0\sqrt{\ell\log\ell}\rfloor .
\end{equation}
Here $C_0$ is sufficiently large in terms of the degrees.
We write $\EE_n$ for expectation on the integers in $[X,2X]$
with uniform probability, and $\Prob_n$ for their probability.

List the primes of $P_i(n)$ with multiplicity as
$p_{i,1}\ge p_{i,2}\ge\cdots$. For a rank $j$ in this list put
\[
           d_{i,j}=\frac{P_i(n)}{p_{i,1}\cdots p_{i,j}} .
\]
At every rank $j$ choose an interval $A_{i,j}\subset(0,1)$ for
each $i$, with endpoints $\alpha_{i,j},\beta_{i,j}$. These
intervals are deterministic and may depend on $X$. Set
\begin{equation}\label{eq:Y}
 Y_j(n)=\prod_i
     \ind_{A_{i,j}}\left(\frac{\log d_{i,j}}{\log p_{i,j}}\right),
   \qquad w_j=\prod_i(\beta_{i,j}^{\kappa_i}-\alpha_{i,j}^{\kappa_i}),
   \qquad c=\prod_i c_{\kappa_i},
\end{equation}
with $Y_j=0$ when any list is too short. Write
$N(n)=\min_i\Omega(P_i(n))$, the last rank available in every
list. We use $z_j$ for coefficients in order to reserve
$a_j,b_j$ for the endpoints in Section~\ref{sec:question}.

\begin{thm}[Maximal inequality]\label{th:bessel}
For every finitely supported complex sequence $z$,
\begin{equation}\label{eq:dual}
   \EE_n\max_{0\le m\le N(n)}
              \abs{\sum_{j\le m} z_j(Y_j(n)-c w_j)}^2
                      \ll_{P_i}\norm{z}_\infty^2+\sum_j|z_j|^2w_j .
\end{equation}
The same bound holds for the maximum over $0\le m\le J_X$
with $Y_j$ set to zero after $N(n)$ as above.
\end{thm}

For a single polynomial $C_0$ can be taken to depend on
$\kappa_1$ alone. The maximum in \eqref{eq:dual} allows us
to stop after reading the entire factorization. The term
$\norm{z}_\infty^2$ pays in particular for the largest
prime factors, about which little information is available.
The centring in the first assertion stops along with the
list. Keeping $cw_j$ indefinitely would make every rank
beyond all the lists contribute a deterministic $-cw_j$.

Here are two useful consequences. For complex weights $a(n)$,
any integer $0\le M(n)\le N(n)$ and any finite set $\cJ$,
\begin{equation}\label{eq:stopped}
 \sum_{j\in\cJ}
   \abs{\EE_n a(n)\ind_{j\le M(n)}(Y_j(n)-c w_j)}
                \ll_{P_i}\norm{a}_2(1+\sqrt{W_{\cJ}}),\qquad
           W_{\cJ}=\sum_{j\in\cJ}w_j .
\end{equation}
Here $\norm{a}_2^2=\EE_n|a(n)|^2$. Choose the phase of each
$z_j$ to make its contribution real and nonnegative, and
apply Cauchy's inequality. By subtraction, any interval of
available ranks chosen separately for each argument is allowed.
Taking arbitrary $z_j$ and using duality gives
\begin{equation}\label{eq:bessel}
     \sum_{j\ge1}
       \abs{\EE_n a(n)\ind_{j\le M(n)}(Y_j(n)-c w_j)}^2
                           \ll_{P_i}\norm{a}_2^2 .
\end{equation}
In both estimates we may instead take $M=J_X$, by the second
assertion of the theorem.

\begin{cor}\label{cor:joint}
For each $i$ take $f_i=\mu$ or $\lambda$. Write $Y_j^*$ for
$Y_j$ with the additional requirement that the first $j$ primes
be distinct in each list for which $f_i=\mu$. For every
$\cJ\subset[1,J_X]\cap\Z$ with $W_{\cJ}\ge1$,
\begin{equation}\label{eq:joint}
  \sum_{n\in I}\prod_i f_i(P_i(n))
    = \frac{1}{cW_{\cJ}}\sum_{j\in\cJ}(-1)^{sj}
            \sum_{n\in I}Y_j^*(n)\prod_i f_i(d_{i,j})
           +O_{P_i}(X/\sqrt{W_{\cJ}}).
\end{equation}
Terms with a missing rank are read as zero.
\end{cor}

\begin{proof}
Use $a(n)=\ind_I(n)\prod_i f_i(P_i(n))$ in \eqref{eq:stopped}
with $M=J_X$. When $Y_j$ is nonzero, $d_{i,j}<p_{i,j}$,
so the two parts are coprime. A repeated prime among the first
$j$ gives zero for M\"obius, while the Liouville sign still
counts all $j$ primes. Thus $a(n)Y_j(n)$ equals the summand
with $Y_j^*$ and the sign $(-1)^{sj}$ on $I$.
\end{proof}

Taking $s=1$ proves Theorem~\ref{th:all}, since on the support
the removed primes are determined by the factorization.
For a product such as $(n^2+1)(n^2+2)$ we may keep two
separate lists at a common rank. In this example the external
sign in \eqref{eq:joint} is always positive.

In proving \eqref{eq:dual} we may and do take a nonzero
vector of coefficients. From here to the end of
Section~\ref{sec:lists} we normalize
\begin{equation}\label{eq:norm}
             \norm{z}_\infty^2+V=1,\qquad V=\sum_j|z_j|^2w_j .
\end{equation}

%% file: process.tex
\section{How the interval length enters the fourth moment}\label{sec:process}

Use independent Poisson processes of rate one on $[0,\infty)$
with arrival times $T_{i,1},T_{i,2},\ldots$ for $1\le i\le s$.
We will match a prime in the $i$th list to a time $T$ for
which its logarithm is proportional to $e^{-T/\kappa_i}$.
Only ratios within one list enter the next lemma. Define
\begin{equation}\label{eq:Ri}
 R_{i,k}=\sum_{l>k}e^{(T_{i,k}-T_{i,l})/\kappa_i}
      =U_{i,k}^{1/\kappa_i}(1+R_{i,k+1}),\qquad
                   U_{i,k}=e^{T_{i,k}-T_{i,k+1}} .
\end{equation}
The $U_{i,k}$ are independent uniforms on $(0,1)$.
For fixed $i$, $R_{i,k}$ has the generalized Dickman law of
parameter $\kappa_i$. See \cite{BG,BM} for both descriptions.
It is independent of $T_{i,k}$.

We record the normalization. Suppress the indices and let
$\kappa=\kappa_i$. Conditional on the next ratio $R'$, the
density at $u>0$ is
$\kappa u^{\kappa-1}(1+R')^{-\kappa}\ind_{u<1+R'}$.
In particular it is bounded by $\kappa$. For $0\le u\le1$,
\begin{equation}\label{eq:c}
        \Prob(R\le u)=u^\kappa\,\EE(1+R')^{-\kappa}
                                  =c_\kappa u^\kappa .
\end{equation}
Indeed, by the exponential formula for a Poisson process,
\[
 \EE e^{-tR}
      =\exp\left(-\kappa\int_0^t(1-e^{-x})\,\frac{\dd x}{x}\right)
                 \sim e^{-\kappa\gamma_0}t^{-\kappa}.
\]
The integral is $\log t+\gamma_0+o(1)$, as one sees first
at integers $t$ by replacing $e^{-x}$ by $(1-x/t)^t$.
The resulting integral is the harmonic sum and the difference
tends to zero by dominated convergence. Integration of the
density up to one gives the same asymptotic with constant
$\kappa!\,\EE(1+R')^{-\kappa}$.

\begin{lem}\label{lem:fourth}
Fix nonnegative integer shifts $r_i$, put $r_*=\max_i r_i$, and set
\[
        Y_j^\circ=\prod_i\ind_{A_{i,j}}(R_{i,j-r_i})\qquad(j>r_*).
\]
Under \eqref{eq:norm}, uniformly in the shifts and intervals,
\[
            \EE\max_{m\ge r_*}\abs{\sum_{r_*<j\le m}z_j
                                      (Y_j^\circ-c w_j)}^4\ll_{P_i}1 .
\]
\end{lem}

\begin{proof}
Let $\mathcal F_j$ be generated by $U_{i,k}$ for all $i$ and
$k\ge j-r_i$. The important feature of \eqref{eq:Ri} is that
the entire interval $A_{i,j}$ lies below $1+R_{i,j-r_i+1}$.
Thus even for a very short interval,
\[
 \EE(Y_j^\circ\mid\mathcal F_{j+1})=w_j W_j,\qquad
 W_j=\prod_i(1+R_{i,j-r_i+1})^{-\kappa_i},\qquad \EE W_j=c .
\]
Write $M_j=Y_j^\circ-w_j W_j$ and $G_j=W_j-c$. We treat
$z_j M_j$ and $z_j w_j G_j$ separately.

In decreasing order of $j$, the $M_j$ are martingale differences
of modulus at most one with conditional second moment at most
$w_j$. Take real coefficients first. Upon adding $z_j M_j$ to
the preceding sum $D$, the increase in the fourth moment is at
most $8 z_j^2 w_j\EE D^2+3 z_j^4 w_j$, by expansion and
$2|z_j D|\le D^2+z_j^2$. We have $\EE D^2\le V$. Summation
gives $O(V^2+\norm{z}_\infty^2 V)$. Doob's maximal inequality
gives the same bound for the maximum over suffixes, and hence
over prefixes by subtraction. Indeed if $D_*$ is the maximum
absolute partial sum in martingale order and $D_f$ the final sum,
conditioning at the first crossing gives
$t\Prob(D_*>t)\le\EE |D_f|\ind_{D_*>t}$. Integrating against
$4t^2\dd t$ and using H\"older gives
$\norm{D_*}_4\le(4/3)\norm{D_f}_4$. Separate real and imaginary
parts for the complex case.

For $G_j$ put $d_j'=z_jw_j$, so $\sum |d_j'|^2\le V$.
Truncating \eqref{eq:Ri} after $m$ terms costs
$\kappa_i(\kappa_i/(1+\kappa_i))^m$ in mean absolute value.
Let $\theta=\max_i\kappa_i/(1+\kappa_i)<1$. By boundedness
and the Lipschitz estimates for $(1+u)^{-\kappa_i}$, truncating
each ratio in $W_j$ at this distance changes $G_j$ by
$O(\theta^m)$ in $L^1$.

For $u\le v\le w\le y$ above $r_*$, truncate $G_u$ at distance
$v-u$ and centre again. The resulting variable depends only
on gaps up to the arrivals at indices $v-r_i+1$. The last three
variables use only subsequent gaps. Independence gives
\[
             \abs{\EE G_u G_v G_w G_y}\ll\theta^{v-u}.
\]
The cost of centring is bounded by the mean truncation error.
Alternatively truncate the first three variables at respective
distances $y-u,y-v,y-w$ and use $\EE G_y=0$. This gives
$O(\theta^{y-w})$. These estimates include coincident indices
by the trivial bound when the relevant distance is zero.
Taking their geometric mean and using
\[
       \sum_{u\le v}|d_u' d_v'|\theta^{(v-u)/2}
                                  \ll_\theta\sum |d_u'|^2
\]
gives the fourth moment bound on any one interval
of ranks, by expanding the fourth power.

For clarity we include the maximal argument of M\'oricz type \cite{Moricz}.
The all-zero case is immediate. Ignore zero coefficients and give each remaining index mass
$|d_j'|^2$, normalizing total mass to one. Split the ordered
indices at the first pivot where the cumulative mass reaches
one half. Recurse on the two sides, each excluding the pivot
and carrying at most half the mass. At depth $d$ the sum of
the squares of the masses of all nodes is at most $2^{-d}$.
At each such node keep the sum on its left child and the
term at its pivot. The maximum over all nodes at that depth
of the absolute values kept has fourth norm $O(2^{-d/4})$,
by adding the interval fourth moments.
Any prefix is a disjoint union of at most one left child and
one pivot per depth. Minkowski's inequality and geometric
summation prove the lemma.
\end{proof}

The shifts are fixed only for this calculation. In the actual
factorizations they will count the primes above a moving
threshold. We use a fourth moment so that we can sum the
cost of taking a maximum over the shifts against a small
exceptional probability.

%% file: lists.tex
\section{Lists of primes on polynomial values}\label{sec:lists}

Put $P=\prod_i P_i$, $D=\deg P$. Let $\rho_i(q)$ count roots of
$P_i$ modulo $q$ and let $\rho(q)$ do the same for $P$.
These functions are multiplicative and bounded on prime powers
by a constant depending on $P$. Indeed a B\'ezout relation
between $P$ and $P'$ with constant right hand side $b\ne0$
gives $\ord_p P'(n)\le\ord_p b$ at roots modulo $p^l$ for
$l>\ord_p b$. When $l>2\ord_p b$, two such roots in a common
class modulo $p^{1+\ord_p b}$ agree modulo $p^{l-\ord_p b}$
by Taylor expansion. This proves the bound, using the degree
bound over the residue field when $p\nmid b$.
Outside finitely many primes the root sets of the $P_i$
are disjoint.

We use the fixed-field prime ideal theorem in the form
\begin{equation}\label{eq:mertens}
 \sum_{p\le t}\frac{\rho_i(p)}p
       =\kappa_i\log\log t+b_i+O_P(e^{-c_i\sqrt{\log t}})
                                \qquad(t\ge2)
\end{equation}
for some constants $b_i$ and $c_i>0$.
Indeed each irreducible factor counts the degree-one primes
in its root field outside finitely many rational primes. The
prime ideal theorem with the classical zero-free region and
partial summation give \eqref{eq:mertens}. Prime ideals of
higher degree contribute a constant with tail $O_P(t^{-1/2})$
and a real exceptional zero of a fixed field is absorbed by
the error. For the fixed-field estimate of Lagarias and
Odlyzko \cite{LO} see the form in \cite[Theorem~1.1]{HM}.
For a linear factor use the prime number theorem over $\mathbb Q$.

\subsect{An upper bound for complete lists}
Here is the form of Selberg's upper bound that we use twice.
Let $\cP$ be a set of primes with forbidden proportions
$0<g(p)\le1/2$. Suppose
$\sum_{p\in\cP}g(p)\log p\le\frac12\log V$.
Extend $g$ multiplicatively on squarefree products of these
primes, and restrict $r,s$ to such products up to $V$.
There are real weights with
\begin{equation}\label{eq:selberg}
 \xi_1=1,\quad |\xi_r|\le\tau(r),\qquad
 \sum_{r,s}\xi_r\xi_s g([r,s])
         \le 2\prod_{p\in\cP}(1-g(p)),
\end{equation}
where $[r,s]$ is the least common multiple and $\tau$ counts
positive divisors. To see this put $h(p)=g(p)/(1-g(p))$,
extend $h$ multiplicatively, put $G=\sum_r h(r)$ and prescribe
\[
           y_d=\sum_{d\mid r}\xi_r g(r)=\mu(d)h(d)/G
\]
on the same finite set. Inversion gives $\xi_1=1$ and
$|\xi_r|\le h(r)/g(r)\le\tau(r)$. The quadratic sum is
$\sum_d y_d^2/h(d)=1/G$. In the unrestricted product for
$G$ the mean of the logarithm under normalized weights is
$\sum_p g(p)\log p$. Thus truncation retains at least half the
mass. On an object with none of the forbidden primes the
square of the sum of the $\xi_r$ over products of its forbidden
primes is one. On every other object it is nonnegative.

Put
\[
            y_h=X^{1/h},\qquad h_0\le h\le H=\lceil L/\log z_0\rceil,
\]
where $z_0$ is a fixed constant above the exceptional primes
with $\rho(p)/p\le1/2$ for $p>z_0$, and $h_0$ is a sufficiently
large fixed integer depending on $D$. On $z_0<p\le y_h$ give $p$ label $i$ if $p\mid P_i(n)$,
leaving it unlabelled otherwise. Write $D_h$ for the product
of the labelled primes, each used once. Our comparison law
chooses labels independently across primes, with probabilities
\[
  g_i(p)=\rho_i(p)/p,\qquad
  \Prob(p\text{ unlabelled})=1-g(p),\qquad g(p)=\sum_i g_i(p).
\]
Write $\EE_{\rm ind}$ for expectation under this law.

\begin{lem}\label{lem:dom}
For every nonnegative function $V_0$ of the whole labelled list,
uniformly in $h$,
\begin{equation}\label{eq:dom}
 \EE_n \ind_{D_h\le X^{1/4}}V_0\ll_P\EE_{\rm ind}V_0,\qquad
                    \Prob_n(D_h>X^{1/4})\ll_P e^{-h/8}.
\end{equation}
\end{lem}

\begin{proof}
Prescribe a list of product $d\le X^{1/4}$, and write $\rho'(d)$
for the product of the $\rho_i(p)$ for its prescribed labels.
For the remaining primes with $g(p)>0$ use the square in
\eqref{eq:selberg} with $V=X^{1/16}$. The logarithmic condition
follows from $\sum g(p)\log p\le DL/h+O_P(1)$.
For a pair $r,s$ in the square, progression counting gives
\[
          \frac{\rho'(d)}{d} g([r,s])+
                O\left(\frac{\rho'(d)\rho([r,s])}{X}\right)
\]
for the probability of the prescribed divisibilities and
those of $[r,s]$. This uses $(d,rs)=1$. The sum of the absolute
errors with weights is at most
$\rho'(d)X^{-1+1/8+o(1)}$.
By \eqref{eq:mertens} the product of the absence probabilities
is $\gg_P L^{-\sum_i\kappa_i}$. Thus the error is bounded by the
probability of this list under the independent law, as is the
main term up to a constant by \eqref{eq:selberg}. Sum over lists.

If $D_h>X^{1/4}$ it has a divisor $w\in[X^{1/8},X^{1/4}]$,
by successive multiplication. For $\sigma=h/L$,
\[
   e^{h/8}\le w^\sigma
       =\sum_{d\mid w}\prod_{p\mid d}(p^\sigma-1)
       \le \sum_{\substack{d\mid D_h\\ d\le X^{1/4}}}
                                    \prod_{p\mid d}(p^\sigma-1).
\]
By counting roots the last expression has expectation at most
a constant times $\prod_{p\le X^{1/h}}(1+(p^\sigma-1)\rho(p)/p)$.
Its logarithm is bounded since $p^\sigma-1\ll\sigma\log p$.
\end{proof}

\subsect{A comparison that reaches the bottom of the list}
For label $i$, list the corresponding primes as
$q_{i,1}>\cdots>q_{i,l_i}$. Define
\[
  \widehat R_{i,k}=\sum_{k<u\le l_i}\log q_{i,u}/\log q_{i,k}
                                     \qquad(1\le k\le l_i).
\]
Fix nonnegative integer shifts $r_i$, put $r_*=\max_i r_i$
and $N_r=\min_i(r_i+l_i)$. For $r_*<j\le N_r$ write
$\widehat Y_j=\prod_i\ind_{A_{i,j}}(\widehat R_{i,j-r_i})$.
Let $E_r$ count the pairs $(i,j)$ in this range where
$\widehat R_{i,j-r_i}$ is within $(\log q_{i,j-r_i})^{-1/2}$
of either endpoint of $A_{i,j}$. Under \eqref{eq:norm} put
\[
 B_r=E_r+\max_{r_*\le m\le N_r}
        \abs{\sum_{r_*<j\le m} z_j(\widehat Y_j-cw_j)} ,
\]
where the maximum is zero if there is no such prefix.

\begin{lem}\label{lem:coupling}
Uniformly in $h$, the fixed shifts and the intervals,
$\EE_{\rm ind} B_r^4\ll_P1$.
\end{lem}

\begin{proof}
We arrange that every list has probability under the
independent law at most a constant times that of a corresponding
event of the Poisson processes. This avoids accumulating
additive errors in probability near the last ranks.

For label $i$ lay off successive cells of lengths
\[
                      \lambda_i(p)=g_i(p)/(1-g(p))
\]
in decreasing prime order from time zero.
Require exactly one point of the prescribed label and no
others at a selected prime, and no points at an unselected
prime. The ratio of the independent list probability to the
probability of this event is
\begin{equation}\label{eq:odds}
        \prod_{z_0<p\le y_h}(1-g(p))\exp(g(p)/(1-g(p)))\ll_P1
\end{equation}
because $\sum g(p)^2$ is bounded. The events representing
distinct lists are disjoint. They do not restrict the
processes beyond the cells.

Fix one label, suppress its index, and write $\kappa$ for
its number of factors, $T$ for the final cell endpoint,
$T_k$ for the successive point times. Put
$l(t)=(L/h)e^{-t/\kappa}$. For $t$ in the cell of $p$,
\begin{equation}\label{eq:cells}
             |l(t)-\log p|\ll_P1/\log p,\qquad l(T)\ll_P1 .
\end{equation}
Indeed, by \eqref{eq:mertens}, summing $g_i$ over primes
above $p$ gives $\kappa\log((L/h)/\log p)$ with error
$O_P((\log p)^{-3})$. Using the $\lambda_i$ instead changes this
by $O_P(1/p)$, which also bounds the cell length.
This proves \eqref{eq:cells}, with $z_0$ fixed large enough.
An empty range requires no comparison.

To handle the sharp endpoints, prescribe at most two numbers
$a_k$ in $[0,1]$ for each arrival index $k$. We claim that the
number of indices with $T_k\le T$ for which
\begin{equation}\label{eq:edge}
                      |R_k-a_k|\le C/\sqrt{l(T_k)}
\end{equation}
for either number has bounded fourth moment for any fixed $C$.
On $2^u\le l(t)<2^{u+1}$ the total time is at most $\kappa\log2$.
The number of arrivals there has bounded eighth moment. Since
$R_k$ is independent of $T_k$ with density bounded by $\kappa$,
the expected number satisfying \eqref{eq:edge} on this piece
is $O_{P,C}(2^{-u/2})$, by conditioning on each $T_k$ and
summing. Cauchy's inequality on the event of at least one such
arrival gives a fourth moment $O_{P,C}(2^{-u/4})$. Sum the
fourth norms over $u$, using $l(t)\gg_P1$ in the cells.

Write $p(t)$ for the prime of a cell, and put
\[
       A'=\sum_{T_k\le T}\frac{1}{\log p(T_k)},\qquad
       B'=\sum_{T_k>T} l(T_k),\qquad
       H'=\sum_{T_k\le T}\frac{1}{\sqrt{\log p(T_k)}} .
\]
All three variables have bounded moments of each fixed order.
For $A'$ and $H'$ use $\sum_p \lambda_i(p)/\sqrt{\log p}\ll_P1$,
by partial summation. For $B'$ use
$\int_T^\infty l(t)\dd t=\kappa l(T)$. The summands are bounded,
so the exponential formula for a Poisson process applies.

On the event representing a given list, moving from
$\widehat R_k$ to $R_k$ changes the numerator by at most
$C_P A'+B'$ in units of logarithm and the denominator by
$O_P(1/\log q_k)$, by \eqref{eq:cells}.
If $A'+B'\le\sqrt{\log q_k}$, either a change of the
indicator or a contribution to $E_r$ implies \eqref{eq:edge},
with a fixed $C=C_P'$ and the endpoints at rank $k+r_i$.
To see this, write $\widehat R_k=N/b$ and
$R_k=(N+\Delta N)/(b+\Delta b)$ with $b=\log q_k$.
For any endpoint $a$ the quantities $N-ab$ and
$N+\Delta N-a(b+\Delta b)$ differ by
$\Delta N-a\Delta b=O_P(\sqrt b)$. If they straddle zero,
or if $|N-ab|\le\sqrt b$, the second is $O_P(\sqrt b)$.
Divide by $b+\Delta b\asymp_P b$.
The remaining indices number at most $(A'+B')H'$.

Thus the count of changes and $E_r$ are bounded on all
representing events by a common variable of bounded fourth
moment for each fixed shift vector. We have $|z_j|\le1$.
After the changes we have a prefix in the full processes
of Lemma~\ref{lem:fourth}, stopped no later than the end of
the shortest shifted list. Summing over the disjoint events in
\eqref{eq:odds} proves the lemma.
\end{proof}

\subsect{Restoring small prime powers}
Take the first $h\ge h_0$ with $D_h\le X^{1/4}$. It exists
since the last range is empty. On the event $\cE_h$ that this
index is used, let $r_i$ count all prime factors of $P_i(n)$
above $y_h$, with multiplicity. Thus $r_i\le(D+1)h$.
For $j>r_*$ we compare the true lists with the lists of
distinct primes between $z_0$ and $y_h$, shifted by the $r_i$.
The latter omit the excess copies in that interval
and all primes at most $z_0$.

For primes $p$, put $v_p=\ord_p P(n)$ and $y_0=X^{1/h_0}$.
Define
\begin{align*}
 B_0&=\max(\{z_0\}\cup\{p\le y_0:v_p\ge2\}),\qquad
 H_0=\sum_{\substack{z_0<p\le y_0\\v_p>0}}(\log p)^{-1/2},\\
 A_0&=\sum_{p\le z_0}v_p\log p+
                    \sum_{z_0<p\le y_0}(v_p-1)_+\log p ,
       \qquad x_+=\max(x,0).
\end{align*}
Uniformly in $X$,
\begin{equation}\label{eq:last}
       \norm{A_0}_4+\norm{H_0}_4+
                            \norm{\sum_{p\le B_0}v_p}_2\ll_P1 .
\end{equation}
For $A_0$ and $H_0$ expand the fourth moments and count roots.
At a prime used $u$ times impose only the largest required
valuation $e$, with $O(e^{u-1})$ choices for the other
valuations and the location of the maximum. For $A_0$ the
contribution at $p>z_0$ is $O_P((\log p)^u/p^2)$ as $e\ge2$.
For $H_0$ it is $O_P(1/(p(\log p)^{u/2}))$. These bounds
are summable. The progression errors cost
$O_P(y_0^4L^8/X)$ altogether, since $e\ll_P L$.
The same count gives $\norm{\sum_{p\le t}v_p}_4\ll_P
1+\log\log(3t)$ for $t\le y_0$. Finally
$\Prob_n(B_0>t)\ll_P 1/t+y_0/X\ll_P 1/t$ for $z_0\le t\le y_0$.
Apply Cauchy's inequality on dyadic intervals for $B_0$ to finish
\eqref{eq:last}.

Once any list reaches the first copy of a repeated prime
in the interval or a prime up to $z_0$, the number of common
ranks left, including this one, is at most $\sum_{p\le B_0}v_p$.
The shortened lists end no later than the original ones.
Thus a prefix ending later than $N_r$ can be cut at $N_r$,
charging the remaining terms to the same count of affected
ranks.
At earlier ranks above $r_*$ the primes at the selected
positions agree. Only the logarithm of the remaining product
changes, by at most $A_0$. If $A_0>\sqrt{\log p}$ for a selected
prime, charge one change. This gives at most $A_0 H_0$ changes
since these primes occur only once. Otherwise a change is
counted by $E_r$. Together with \eqref{eq:last}, this bounds
the maximum in \eqref{eq:dual} before squaring by
\begin{equation}\label{eq:transfer}
        O_P\left(h+B_r+A_0 H_0+\sum_{p\le B_0}v_p\right).
\end{equation}
Here the first $r_*$ ranks cost $O_P(h)$. The last two
terms work for all $h$ at once.

\subsect{The unknown shifts}
By Lemma~\ref{lem:dom}, $\Prob_n(\cE_h)\ll_P e^{-h/8}$,
enlarging the constant at $h_0$. For the term $B_r$ in
\eqref{eq:transfer} use all possible shifts. Thus
\begin{align*}
 \EE_n\ind_{\cE_h}\max_{0\le r_i\le(D+1)h} B_r^2
  &\ll_P e^{-h/16}
     \left(\sum_{0\le r_i\le(D+1)h}
           \EE_n\ind_{D_h\le X^{1/4}} B_r^4\right)^{1/2}\\
  &\ll_P e^{-h/16} h^{s/2}
\end{align*}
by \eqref{eq:dom} and Lemma~\ref{lem:coupling}. Summing
over $h$ proves \eqref{eq:dual}. This argument made no
assumption on square factors above $X^{1/h_0}$.

We finish with the deterministic endpoint $J_X$.
We have $\Prob_n(N<J_X)\ll_P\ell^{-5}$. Indeed the choice of
$h>200\log\ell$ has probability $O_P(\ell^{-24})$. For every
earlier $h$ the number of points for label $i$ in the cells
has Poisson mean $\kappa_i\ell-O_P(\log\log\ell)$, by
\eqref{eq:mertens}. Its lower tail at $J_X$ is $O_P(\ell^{-8})$
for $C_0$ large enough, by the exponential moment bound.
Apply \eqref{eq:odds}, then \eqref{eq:dom}, and sum over these
$h$ and the labels. The extra cost in \eqref{eq:dual} up to
a constant factor is at most $c^2J_X^2\Prob_n(N<J_X)$
under \eqref{eq:norm}. This proves Theorem~\ref{th:bessel}.

%% file: inverse.tex
\section{Inverting a restriction on the free factors}\label{sec:inverse}

We now assume \eqref{eq:quad}. Our aim is to use the rank
inequality against a weight supported on values with smaller
prime factors. We first construct such a weight for M\"obius.
The Dirichlet inverse of the constant function $\mathbf1$
is $\mu$. If we restrict the size of the integers on which
$\mathbf1$ is supported before inverting it, every prime
factor seen by the inverse obeys the same restriction.

Fix $\Phi\in C^\infty(\R)$ with $0\le\Phi\le1$,
$\Phi(t)=0$ for $t\le1$ and $\Phi(t)=1$ for $t\ge2$.
Put
\begin{equation}\label{eq:sw}
  S(b)=\Phi((L-\log b)/W),\qquad B_W(b)=1-S(b),\qquad
           1\le W\le 10^{-6}L .
\end{equation}
We also evaluate these functions on positive real numbers.
Write $*$ for Dirichlet convolution, $\ee$ for its identity
and $S^{*-1}$ for the inverse of $S$, which exists since $S(1)=1$.
Define
\begin{equation}\label{eq:F}
        C_f=f*\mathbf1,\qquad F=C_f*S^{*-1}.
\end{equation}
Thus $C_\mu=\ee$ and $C_\lambda$ is the indicator of squares.
The expansion of $S^{*-1}$ in powers of $\ee-S$ at any integer
is finite, and shows that its prime factors must all be below
$Xe^{-W}$ for a nonzero coefficient.

\begin{thm}\label{th:inverse}
For $P$ as in \eqref{eq:quad}, $f=\lambda$ or $\mu$ and
$C_P\ell^2\le W\le 10^{-6}L$, with $C_P$ sufficiently large,
\begin{equation}\label{eq:inverse}
        \sum_{n\in I}f(P(n))=\sum_{n\in I}F(P(n))
                                  +O_{P,\Phi}(XW/L).
\end{equation}
\end{thm}

For fixed $\delta>0$ small and $W=\delta L$, this gives
an error $O_{P,\Phi}(\delta X)$ with a constant independent
of $\delta$. To see what the theorem asks us to estimate,
observe that, for every $m\le\max_{[X,2X]}P$,
\begin{equation}\label{eq:two}
   F(m)= f(m)+(f*\mu*B_W)(m)
                       +(f*\mu*\mu*B_W*B_W)(m).
\end{equation}
Indeed $S=\mathbf1*(\ee-\mu*B_W)$, and each argument in the
support of $B_W$ exceeds $Xe^{-2W}$. The cube of $\mu*B_W$
vanishes in the range. We will estimate the last two terms
in Section~\ref{sec:tails}.

\subsect{A sharp cutoff on the signed variables}
Choose any fixed integer $J\ge3$.
For $2\le k\le J$ put
\[
  \mathcal T_{k,J}=\sum_{n\in I}
    \sum_{\substack{d^2 a_1\cdots a_k b_1\cdots b_{k-1}=P(n)\\
                    a_i\le P(n)^{1/J},\ d=1\ \mathrm{if}\ f=\mu}}
            \prod_{i=1}^k\mu(a_i)\prod_{l=1}^{k-1}S(b_l).
\]
Here and throughout, convolution variables are ordered and
positive. In contrast to the prime lists in \eqref{eq:basic},
there is no size ordering among the $a_i$.

\begin{cor}\label{cor:three}
With the hypotheses of Theorem~\ref{th:inverse},
\begin{equation}\label{eq:depth}
 \sum_{n\in I} f(P(n))
   =\sum_{k=2}^J (-1)^{k-1}\binom Jk \mathcal T_{k,J}
                                  +O_{P,\Phi,J}(XW/L).
\end{equation}
In particular the sum at depth three is
$\mathcal T_{3,3}-3\mathcal T_{2,3}$ up to this error. Each
signed variable is at most the cube root of the value. One
can restrict $d\le X^\sigma$ for any fixed $\sigma>0$ with
an additional error $O_{P,J,\sigma}(X/L^2)$.
\end{cor}

\begin{proof}
At $m=P(n)$ put $Y=m^{1/J}$ and take an arithmetic function
$A_0$ agreeing with $\mu$ up to $Y$. Since $Y<Xe^{-2W}$
for large $X$, $\ee-S*A_0$ is zero up to $Y$.
Expanding $F*(\ee-S*A_0)^{*J}$ at $m$ and using $F*S=C_f$
gives the exact identity
\begin{equation}\label{eq:hb}
       F(m)=\sum_{k=1}^J(-1)^{k-1}\binom Jk
          (C_f*A_0^{*k}*S^{*(k-1)})(m).
\end{equation}
This is the binomial step of \cite{HBid}. Here it is applied
to the inverse of $S$. We can choose $A_0(a)=\mu(a)\ind_{a\le Y}$
separately at each $m$. In particular no smoothness is needed
at the cutoff $Y$.

The $k=1$ term vanishes for $\mu$ and for $\lambda$ requires
$d^2\ge m^{1-1/J}\gg_P X^{4/3}$. For later use we record
\begin{equation}\label{eq:square}
 \#\{(n,d):X\le n\le2X,\ d>Y_0,\ d^2\mid P(n)\}
           \ll_{P,\epsilon} X^\epsilon(X/Y_0+X^{2/3})
                         \quad(1\le Y_0\ll_P X).
\end{equation}
For $d\le X^{2/3}$ sum $\rho(d^2)(1+X/d^2)$.
For larger $d$ fix $u=P(n)/d^2\ll_P X^{2/3}$ and use
\[
             (2An+B)^2-4Au d^2=\Delta .
\]
When $4Au$ is a square, factor the difference of squares.
Otherwise a principal ideal of an element of norm $\Delta$
in the real quadratic field divides $(\Delta)$, with $O_P(1)$
possibilities. Both absolute values of the element are between
$c_P/X$ and $C_P'X$. The absolute values above one of units
are at least $(1+\sqrt5)/2$, by their trace and norm.
There are $O_P(1+\log X)$ possibilities for the generator up
to this height for each ideal. This proves \eqref{eq:square},
as in \cite[Section~18]{Sectors}. The number of remaining
factorizations per pair is $O_{P,J,\epsilon}(X^\epsilon)$
by the divisor bound. This proves both assertions of the
corollary by Theorem~\ref{th:inverse}.
\end{proof}

For $I=(X,2X]$ equation \eqref{eq:depth} yields an equivalence.
For any one fixed depth $J\ge3$, the assertion
$\sum_{n\le y}f(P(n))=o(y)$ holds if and only if
\[
   \lim_{\delta\downarrow0}\limsup_{X\to\infty}
      \frac1X\abs{\sum_{k=2}^J(-1)^{k-1}\binom Jk
                   \mathcal T_{k,J}\big|_{W=\delta L}}=0.
\]
Indeed the forward implication follows by subtraction on
the dyad, and the reverse by dyadic summation. Only the linear
combination is required here. The criterion
uses a different order of limits from a demand for cancellation
at each fixed $\delta$.

%% file: localization.tex
\section{Removing the small cofactor from the weight}\label{sec:local}

We prove Theorem~\ref{th:quad} assuming Theorem~\ref{th:inverse}
and two positive estimates proved below. Throughout this section
$W=\delta L$ with $\delta$ fixed. We will apply
\eqref{eq:stopped} to a bounded function of $F(P(n))$.
For this to be useful the function must have an expression in
the prime logarithms and the one sign $f(d_j)$ that we can see
in \eqref{eq:basic}. We first give that expression in mean.

\begin{lem}\label{lem:remove}
With $m=P(n)$,
\[
                     \EE_n |F(m)|^2\ll_{P,\Phi,\delta}1 .
\]
On any set of arguments, select one factorization $m=dr$ per
argument with $(d,r)=1$ and $d\le X^\sigma$. With the difference
taken to be zero elsewhere,
\begin{equation}\label{eq:remove}
                \EE_n |F(m)-f(d)F(r)|\ll_{P,\Phi,\delta}\sigma .
\end{equation}
The constant is uniform in the selection and in $\sigma\ge0$.
\end{lem}

\begin{proof}
Put $\beta(t)=1-\Phi((1-t)/\delta)$. In \eqref{eq:two} write
$B_W(b)=\beta(\log b/L)$ and multiply $\beta$ by a fixed
smooth cutoff equal to one on $[0,3]$ for Fourier inversion.
At fixed frequencies each of the three terms becomes a
multiplicative function $V$ of $m$. At zero frequency each
gives $f(m)$, since each $\mu*\mathbf1$ cancels.
At a prime $p$, writing $t_p=\log p/L$, the three possibilities are
\[
           -1,\qquad -2+e^{\ii u t_p},\qquad
                   -3+e^{\ii u t_p}+e^{\ii v t_p}.
\]
Take unused frequencies zero. For $\Omega=1+|u|+|v|$ define
a multiplicative majorant $D$ by
\[
        D(p)=1+4\min(1,\Omega t_p),\qquad
               D(p^l)=(l+1)^4\quad(l\ge2).
\]
Then
\[
       |V(p^l)|\le D(p^l),\qquad
       |V(p^l)-f(p^l)|\le 2\Omega l t_p D(p^l).
\]
For $l\ge2$ count the assignments to at most five variables,
the last being determined by the others. Lemma~\ref{lem:positive}
below, applied to $D^2$, gives
\[
                     \EE_n D(m)^2\ll_P(1+\Omega)^{24}.
\]
Indeed $D(p)^2-1\le 24\min(1,\Omega t_p)$.
Split at $\log p=L/\Omega$, using Chebyshev's bound below it
and \eqref{eq:mertens} with one irreducible factor above it.
If $L/\Omega<1$, use \eqref{eq:mertens} throughout.
Minkowski's inequality and rapid decay of the transforms give
the first assertion. For the second, telescope over the prime
powers in $d$. Before integration the difference has modulus
at most $2\Omega D(m)\log d/L$. This bound includes $f(d)=0$
and does not require the selection to be independent of $m$.
\end{proof}

\subsect{The function on a list of distinct primes}
For $r=p_1\cdots p_j$ squarefree, write $t_i=\log p_i/L$.
On $\sum_i t_i<2.1$ define
\begin{equation}\label{eq:uj}
 \begin{split}
 U_j(t)={}&(-1)^j+\sum_{E\subset[j]}(-2)^{j-|E|}\beta(t_E)\\
          &+\sum_{\substack{E,D\subset[j]\\ E\cap D=\varnothing}}
                     (-3)^{j-|E|-|D|}\beta(t_E)\beta(t_D).
 \end{split}
\end{equation}
Then $U_j(t)=F(r)$ for either $f$. Indeed \eqref{eq:two}
holds up to $X^{2.1}$ by the same support argument, and the two
sets in the last sum are ordered. For real $t_i>0$ the expression
vanishes if any $t_i\ge1-\delta$. To check this even off the
arithmetic points, use convolution of functions of subsets by
summing over disjoint ordered unions. The constant one has
inverse $E\mapsto(-1)^{|E|}$. Inverting
$E\mapsto1-\beta(t_E)$ on $[j]$ gives \eqref{eq:uj}, since three
disjoint subsets of mass $>1-2\delta$ cannot occur. In the
expansion of this inverse by ordered partitions every term
vanishes on the block containing an index with $t_i\ge1-\delta$.

For the example $9221^2+1$ at $X=9175$, take the three
odd primes in order and any $0<\delta\le10^{-6}$.
The singles have $\beta=0$ and all pairs and the triple
have $\beta=1$. The last sum in \eqref{eq:uj} is empty
after zero terms are omitted. Hence
\[
                        U_3=-1+3(-2)+1=-6 .
\]
This calculation illustrates the weight alone. We do not apply
the asymptotic estimates at this numerical value of $X$.
In particular the weight can exceed one in modulus. Below we
bound it by applying a single saturation to the whole sum.

\subsect{The error scale for short windows}
Use \eqref{eq:Y} with $s=1$, $A_{1,j}=(a_j,b_j)$ and
$c=c_1$. Fix a nonnegative smooth $\psi$ of integral one
and compact support in $(0,1)$, and put
\[
          \psi_j(u)=\psi((u-a_j)/w_j),\qquad
          Y_j^\psi=\psi_j(\log d_j/\log p_j)
\]
when rank $j$ exists, with zero elsewhere.
Since $\int\psi_j=w_j$, the centre is still $cw_j$.
For any bounded real weight $a(n)$ and $\cJ\subset[1,J_X]$,
\begin{equation}\label{eq:weight}
    \sum_{j\in\cJ}\abs{\EE_n a(n)(Y_j^\psi-cw_j)}
              \ll_{P,\psi}\norm{a}_\infty(1+\sqrt{W_{\cJ}}).
\end{equation}
Indeed, integrate the indicators of $(a_j+w_j v,b_j)$ against
$\psi'(v)\dd v$ on $[0,1]$ in \eqref{eq:stopped} with $M=J_X$.
Thus for each fixed $\epsilon>0$ the ranks where the summand
exceeds $\epsilon w_j$ have bounded total weight, by taking
this set itself for $\cJ$.

The same exceptional weight bound holds with an additional
factor $\ind_I(n)$, simultaneously for all intervals on the
dyad. To see this take the positive and negative parts of
$a$ separately, first for prefixes ending at grid points of
spacing $\eta X$ including the final endpoint. For a nonnegative
weight the two sums being compared are increasing. Between
grid points the normalized sum with $cw_j$ changes by at
most $O(w_j\norm a_\infty(\eta+1/X))$. Choose $\eta$ fixed
sufficiently small for the required precision. Apply the
finite set of grid estimates at a small fraction of that
precision and interpolate by monotonicity. Taking differences
gives the assertion.

\subsect{Localizing the last prime}
Let $\cD_j(C_2)$ be the event that the first $j$ primes
are not all distinct or that the $j$th prime misses the window
\begin{equation}\label{eq:sizewindow}
                  e^{-j-C_2\sqrt j}<t_j<e^{-j+C_2\sqrt j}.
\end{equation}
We will test this event only on existing ranks. For any
$\epsilon>0$ one can take $C_2,J_0$ sufficiently large that
\begin{equation}\label{eq:wrong}
 \sum_{j\in\cJ}\EE_n Y_j\ind_{\cD_j(C_2)}
              \le\epsilon W_{\cJ}+O_{P,\epsilon}(1)
                     \qquad(\cJ\subset[J_0,J_X]).
\end{equation}
A bound on the probability of missing the window without
the factor $Y_j$ would be too expensive for small $w_j$.

Take the first $h$ as in Section~\ref{sec:lists}. The arguments
with $h>H_1$, for a large fixed $H_1$, contribute at most
\[
       O_P\left(e^{-H_1/8}W_{\cJ}
                 +e^{-H_1/16}(1+\sqrt{W_{\cJ}})\right)
\]
by \eqref{eq:stopped}. Choose $H_1$ large in terms of $\epsilon$.
For each remaining $h$ use every shift $r\le3H_1$ and take $J_0$
larger than these shifts. In passing to the ideal variables
$Y_j^\circ$ the total cost of changed indicators and positions
is $O_{P,H_1}(1)$ in expectation. Indeed the ranks affected by
repeated or small primes and changes across endpoints are
counted in the proof of \eqref{eq:transfer} and
Lemma~\ref{lem:coupling}. Use \eqref{eq:dom} and
\eqref{eq:odds} for each of the finitely many choices.
At the other ranks the cell of the actual prime gives, with
$k=j-r$,
\[
                 \log t_j=-\log h-T_k+O_P(1).
\]
Outside \eqref{eq:sizewindow} we have
$|T_k-k|\ge C_2\sqrt j/2$ for all sufficiently large $j$.
The test $Y_j^\circ$ depends only on gaps after $T_k$ and
has mean $cw_j$. The variance of $T_k$ is $k$, so this costs
$O_P(w_j/C_2^2)$ per choice of $h,r$. Take $C_2$ large enough
after $H_1$.

Inside \eqref{eq:sizewindow} the logarithms of all removed
primes exceed $Le^{-J_X-C_2\sqrt{J_X}}$, which grows faster
than every power of $\ell$ by \eqref{eq:jx}. The probability
of a repeated prime above this threshold is $o(1/\ell)$.
Sum $\rho(p^2)(p^{-2}+O(1/X))$ up to $X^{2/3}$ and use
\eqref{eq:square} beyond. This finishes \eqref{eq:wrong}.
In particular the ranks at which the summand exceeds
$2\epsilon w_j$ have bounded total weight.

\subsect{Assembly}
The profile $\psi$ is fixed once and for all, independently
of $\tau$ and the endpoints $a_j,b_j$. Use
Theorem~\ref{th:inverse} with $\delta$ sufficiently small
for its error to be at most $\tau X/10$. Take a smooth odd
function $s_M$ of Lipschitz constant one, equal to the identity
on $[-M,M]$, constant above $2M$ and bounded by $2M$.
By Lemma~\ref{lem:remove},
\[
         \sum_{n\in I}\abs{F(m)-s_M(F(m))}\ll_{P,\Phi,\delta} X/M .
\]
Fix $M$ so this costs at most $\tau X/10$. Multiply these
estimates by $w_j$. By \eqref{eq:weight} and its interval
version we can replace $w_j s_M(F(m))$ in the sum by
$c^{-1}Y_j^\psi s_M(F(m))$ at cost at most $\tau w_j X/10$
outside a set of ranks of bounded total weight. We allow this
same cost and type of exception at each of the following steps.

Insert a smooth cutoff in $t_j$ equal to one on
\eqref{eq:sizewindow}, supported strictly inside a wider
window of the same form, and require distinct primes.
Use \eqref{eq:wrong} with $\epsilon$ sufficiently small, since
$Y_j^\psi\le\norm\psi_\infty Y_j$. Choose $C_1$ larger
still for \eqref{eq:region}. To exclude the central subproducts
multiply by a smooth cutoff for each $E\subset[j]$
which is zero for $|1-t_E|\le2\kappa$ and one for
$|1-t_E|\ge3\kappa$. All cutoffs take values in $[0,1]$.
Any change requires a divisor of $m$ in
$[X^{1-4\kappa},X^{1+4\kappa}]$. By Lemma~\ref{lem:divisor}
below, the probability of this event is as small as desired
for $\kappa<\delta/10$ sufficiently small. Apply \eqref{eq:weight}
with the indicator of this event. This charges its cost at
scale $w_j$, just once per argument, with no factor $2^j$.

The support now ensures
\[
        x=\log d_j/L<b_j t_j\le e^{-j+C_1\sqrt j},\qquad
                      (d_j,p_1\cdots p_j)=1 .
\]
Increase $J_0$ so that the last upper bound on $x$ is
below $\kappa/20$. Replace $s_M(F(m))$ by
$f(d_j)s_M(U_j(t))$, using that $s_M$ commutes with
multiplication by $0,1,-1$. By \eqref{eq:remove} the error
divided by $X$ is $O_{P,\Phi,\delta,\psi}(e^{-j+C_1\sqrt j})$,
summable over all ranks. Thus the ranks where it exceeds
$\tau w_j/10$ again have bounded total weight. All estimates up to this
point allow the intervals to be chosen after the constants.
The test for the chosen intervals is now
\begin{equation}\label{eq:test}
                  c^{-1}\psi_j(x/t_j)s_M(U_j(t))
\end{equation}
times the cutoffs above. In particular its bound is independent
of $j$ and $w_j$.

It remains to put the test on the open set in
\eqref{eq:region}. Insert a smooth cutoff to
$|2-x-t_{[j]}|<\kappa/10$ equal to one near zero difference,
which costs nothing for large $X$. Since the primes are
ordered, we may put lower cutoffs on every $t_i$ strictly above
$e^{-j-C_1\sqrt j}$, equal to one already at the lower end
of the support of the window in $t_j$. Multiply also by
cutoffs in $x/t_i$ equal to one from zero through the upper
end of the support of $\psi_j$ and vanishing a little before $b_j$.
The lower bound $x>a_j t_*$ follows from $x>a_j t_j$.
These extensions leave \eqref{eq:test} unchanged on the ordered
lists. The vanishing property of \eqref{eq:uj} gives the
remaining upper bounds on $t_i$. Extending by zero now gives
smooth compactly supported tests. Enlarging the final bound
on their norms to accommodate the constant in \eqref{eq:test}
completes Theorem~\ref{th:quad}.

%% file: positive.tex
\section{Positive multiplicative weights}\label{sec:positive}

We need two upper bounds. The first is a fixed-polynomial
case of the type considered by Nair and Tenenbaum \cite{NT}
and Henriot \cite{Hen,HenErr}. We include a proof because the
multiplicative function varies with the Fourier frequencies.
The second version retains a small divisor on which one can
impose additional congruences.

\begin{lem}\label{lem:positive}
Let $G$ be multiplicative, with $G(1)=1$,
$1\le G(p)\le G(p^2)\le\dots$ and $G(p^a)\le(a+1)^B$ for
some fixed $B\ge1$. Then
\begin{equation}\label{eq:positive}
         \sum_{X\le n\le2X}G(P(n))
              \ll_{P,B} X\exp\left(\sum_{p\le X}
                      (G(p)-1)\frac{\rho(p)}p\right).
\end{equation}
\end{lem}

\begin{proof}
Denote the exponential by $E$. Let $S_h$ be the part of
$P(n)$ on primes $\le X^{1/h}$, with multiplicity. Choose the
first integer $h\ge16$ with $S_h\le X^{1/4}$. The other prime
factors number at most $3h$, so their cost is at most
$e^{C h}$ with $C=3B\log2$. Fix $D>8(C+1)$ and stop at
$h_{\max}=\lfloor L/(10D)\rfloor$.

For $\sigma=0$ or $Dh/L$ use
\[
  G(u)u^\sigma=\sum_{d\mid u}g_\sigma(d),\qquad
  g_\sigma(p^a)=G(p^a)p^{a\sigma}
                         -G(p^{a-1})p^{(a-1)\sigma}\ge0 .
\]
On primes up to $X^{1/h}$ we have
\[
  \prod_{p\le X^{1/h}}\left(1+\sum_{a\ge1}
                     g_\sigma(p^a)\frac{\rho(p^a)}{p^a}\right)
                                              \ll_{P,B,D} E.
\]
Higher powers converge uniformly as $\sigma\le1/10$.
The change at the first power costs
$O_{P,B,D}(\sum_{p\le X^{1/h}}\sigma\log p/p)=O_{P,B,D}(1)$
in the logarithm.

For $h=16$ use $\sigma=0$, expand on $S_h$ and count in
progressions for $d\le X^{1/4}$. For $h>16$ with
$S_h\ge X^{1/8}$ take $\sigma=Dh/L$. The same count gains
$e^{-Dh/8}$. Otherwise $S_{h-1}/S_h$ has a divisor $b$
in $(X^{1/8},X^{1/4}]$ by successive multiplication, since
$S_{h-1}>X^{1/4}$. Over such witnesses,
\[
   \sum_b\frac{\rho(b)}b
   \le e^{-Dh/8}
     \prod_{X^{1/h}<p\le X^{1/(h-1)}}
         \left(1+\sum_{a\ge1}
                    \frac{\rho(p^a)}{p^{a(1-\sigma)}}\right)
                    \ll_{P,D} e^{-Dh/8}
                    \quad(\sigma=Dh/L).
\]
Here $p^\sigma\le e^{2D}$ and the sum of reciprocals of the
primes in the interval is bounded. Expand on $S_h$ with
$\sigma=0$. Now $(b,d)=1$ and $bd\le X^{1/2}$, so counting
in progressions costs $O(X)$ times the product of the two
densities. After including the cost $e^{Ch}$ the sum over
$h$ converges.

If no $h$ works, $S_{h_{\max}}$ has a divisor in
$(X^{1/4},X^{1/3}]$ with all primes at most $e^{20D}$.
There are $L^{O_D(1)}$ possibilities, each with a bounded
number of roots depending on $P,D$. Since
$G(P(n))\le\tau(P(n))^B=X^{o(1)}$, progressions give a
negligible contribution.
\end{proof}

In particular the fixed moments of $\tau(P(n))$ sum to
$O(XL^{O(1)})$ and for any fixed $a\ge0$ we also have
$\sum_{m\le X^3}\tau(m)^a/m\ll_a L^{O_a(1)}$ by an Euler product.
As usual $L^{O(1)}$ may change from line to line.

\subsect{Retaining a divisor}
Put $\gamma=10^{-4}$, $z=X^{\gamma/10}$, and suppose
\[
      1\le V\le (\gamma/10)L,\qquad y=e^V,\qquad \Omega\ge1 .
\]
Let $S_y^+(m)$ denote the full part of $m$ on primes up to $y$.
The superscript distinguishes this part from the smooth weight
in \eqref{eq:sw}. Take a fixed integer $B\ge1$ and define
$G_\Omega$ to be multiplicative, one on powers of primes above
$y$, and otherwise given by
\begin{equation}\label{eq:g}
 G_\Omega(p)=(1+2\min(1,\Omega\log p/V))^B,\qquad
 G_\Omega(p^a)=(2a+1)^B\quad(a\ge2).
\end{equation}
We also allow $G_\Omega=1$. Fix $K=\lceil 10/\gamma\rceil$,
$\sigma_0=1/(100 K)$, and put
\[
          D_\Omega(m)=S_y^+(m)^{\sigma_0/V}G_\Omega(m),\qquad
                   \mathbf1*h=D_\Omega^K ,
\]
where the $K$th power is pointwise. Then $h$ is nonnegative.

\begin{lem}\label{lem:short}
For $m\le X^3$,
\begin{equation}\label{eq:short}
             D_\Omega(m)\le
                      \sum_{\substack{d\mid m\\d\le X^\gamma}}h(d).
\end{equation}
For any nonnegative multiplicative $g$ with $g(p^a)\le C p^{-a}$,
\begin{equation}\label{eq:euler}
      \sum_d h(d)g(d)\ll_{B,C}(1+\Omega)^{O_{B,C}(1)} .
\end{equation}
Consequently
$\sum_{X\le n\le2X}D_\Omega(P(n))\ll_{P,B} X(1+\Omega)^{O_{P,B}(1)}$.
\end{lem}

\begin{proof}
Split the prime powers in $S_y^+(m)$ into blocks. Use $p$
for a single occurrence, and blocks $p^2,p^3$ for any higher
power. Pack the blocks consecutively into groups of product
at most $X^\gamma$ by closing a group only when the next block
would exceed capacity. Except for the last, each group has
logarithm $>7\gamma L/10$, so there are at most $K$.
For products $m_i$ of the groups we have
\[
            D_\Omega(m)\le\prod_i D_\Omega(m_i)
                                      \le \max_i D_\Omega(m_i)^K .
\]
Indeed when a power is split between groups all its nonzero
exponents $a_i$ are at least two, and
$1+2\sum a_i\le\prod(1+2a_i)$. This explains the separation
of the single occurrences. Expanding the last power proves
\eqref{eq:short}, with the empty case immediate.

For $p\le y$,
\[
   h(p)\ll_B\min(1,\Omega\log p/V),\qquad
   h(p^a)\le(2a+1)^{BK}p^{a/(100V)}\quad(a\ge2).
\]
The higher powers are summable. Splitting at $\log p=V/\Omega$
as in Lemma~\ref{lem:remove} gives \eqref{eq:euler}.
Now count in progressions in \eqref{eq:short} and use
$g(d)=\rho(d)/d$.
\end{proof}

%% file: matrices.tex
\section{Divisor incidences in a dyadic interval}\label{sec:matrices}

In the two correction terms from \eqref{eq:two} a product
of primes outside a short initial range can lie on either side
of $X$. To retain a sieve factor in this range, count the divisor
and quotient as values of one binary quadratic form on the two
columns of a matrix. We use \cite[Lemma~2.1]{Quad} in the
determinant-one case, as in \cite[Section~3]{Bands}. We give
the range and local probabilities here.

\subsect{Two versions of a sieve bound}
Keep $V,y,z,D_\Omega$ of Section~\ref{sec:positive}. A good split
prime is a prime $p>5$, $p\nmid2A\Delta$, at which $\Delta$ is
a square. Write $\omega_*(m)$ for the number of good split
primes in $(y,z]$ dividing $m$, and put $P^-(1)=\infty$.
For $Q<q\le2Q$ write $q\sim Q$.

\begin{lem}\label{lem:column}
Let $X^{0.98}\le Q\le X^{1.02}$. For a fixed $0<v\le1$,
\begin{align}
  \sum_{\substack{X\le n\le2X,\ q\sim Q\\ q\mid P(n),\ P^-(q)>z}}
      D_\Omega(P(n))
       &\ll \frac X L(1+\Omega)^{O(1)},                         \label{eq:rough}\\
  \sum_{\substack{X\le n\le2X,\ q\sim Q\\ q\mid P(n),\ P^-(q)>y}}
       D_\Omega(P(n))\,v^{\omega_*(P(n))}
       &\ll \frac X V(V/L)^{2(1-v)}(1+\Omega)^{O(1)} .          \label{eq:tilt}
\end{align}
The constants may depend on $P,B,v$. In both estimates
$D_\Omega(P(n))=D_\Omega(P(n)/q)$.
\end{lem}

\begin{proof}
Put $u=P(n)/q$. The integral quadratic form with coefficients
$[u,2An+B,Aq]$ has discriminant $\Delta$. From the finite list
of proper classes of forms of this discriminant choose one
representative $\mathcal Q$ in each class, allowing imprimitive
forms and taking positive forms in the definite case.
There are columns $w,z'$ satisfying
\[
  \det(w,z')=1,\quad \cQ(w)=u,\quad \cQ(z')=Aq,\quad
      \cQ(w+z')-\cQ(w)-\cQ(z')=2An+B .
\]
These data determine the incidence. We count a box containing
representatives and can omit the fixed congruences needed in
the converse direction.

Write $Y=X^2/Q$, $Z=\max(X,Y)$. We may arrange
$\norm{w}\asymp_P\sqrt Y$ and $\norm{z'}\ll_P\sqrt Q$.
In the definite case this follows directly from the norms.
In the indefinite case use coordinates in which the form is a
product. A generator of a subgroup of proper automorphisms
acts by $(x_1,x_2)\mapsto(\eta x_1,\eta^{-1}x_2)$ for a fixed
$\eta>1$ by the Pell equation. Take a representative with
both first-column coordinates comparable in modulus to $\sqrt Y$.
The polar product and determinant then give the claimed bound
on both coordinates of the second column. After a rotation
through a multiple of $\pi/2$, changing the form as well, the
matrix has entries
$\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$
with $a\asymp_P\sqrt Y$, $|c|\ll_P\sqrt Y$, $|b|\ll_P\sqrt Q$.

For interval constraints on these three entries, one class of
determinant one modulo $l\le Z$ has count
\begin{equation}\label{eq:boxcount}
    \frac{|I_b||I_c|\int_{I_a}\dd s/s}
              {\zeta(2)l^3\prod_{p\mid l}(1-p^{-2})}
          + O_{P,\epsilon}(Z^{1+\epsilon}Y^{-1/4})
\end{equation}
by \cite[Lemma~2.1]{Quad}. Indeed $\sqrt Q\le Z/\sqrt Y$.
The total main mass over all classes is $O_P(X)$,
and the error per class is $O_P(X^{0.81})$ with $\epsilon$
small enough.

For a uniform matrix of determinant one modulo a prime power,
each column is uniform among primitive vectors. Consequently
the proportion $g_0(d)$ with $d\mid\cQ(w)$ is multiplicative
and $g_0(p^a)\ll_P p^{-a}$. Use either affine chart for the
primitive direction and the bounded number of roots of the
dehomogenized form at $p^a$. At a good split prime the two
zero directions are distinct. The probabilities of a zero on
the second column and of a zero on at least one column are
respectively
\begin{equation}\label{eq:dens}
             g_1(p)=\frac{2}{p+1},\qquad
             g_2(p)=\frac{4}{p+1}-\frac{2}{p(p+1)} .
\end{equation}
For the latter, condition on the first direction. The second
is uniform on the other $p$ directions.

Apply \eqref{eq:short} on $u$, fixing $d\mid u$,
$d\le X^\gamma$. For \eqref{eq:rough} sieve the second column
at the good split primes up to $z$ not dividing $d$.
For \eqref{eq:tilt} do this up to $y$ and independently select
each good split prime in $(y,z]$ with probability $1-v$.
At selected primes sieve both columns. The probability of
passing these latter tests on any given incidence is exactly
$v^{\omega_*(P(n))}$. A prime occurring on both columns
counts once. In both applications the omission of the primes
dividing $d$ allows direct multiplication by $g_0(d)$.

For each choice of primes use \eqref{eq:selberg} with level
$X^\gamma$. Both densities in \eqref{eq:dens} are at most
$1/2$ and at most $4/p$, so the logarithmic condition follows
from $4\log z+O(1)<\frac12\gamma L$ for large $X$.
Majorize the incidence weight by the square on the full
boxes before expanding. By \eqref{eq:boxcount} and the Chinese
remainder theorem, the contribution of the main terms is at most
a constant times
\[
     X g_0(d) \prod_{\text{sieved }p}(1-g(p)),
\]
using the appropriate density at each prime.
At good split primes the sum of $2/p$ up to $x$ is
$\log\log x+O_P(1)$ with a constant and a vanishing remainder
by \eqref{eq:mertens}. Thus in the first case the product
is $O_P(1/L)$ up to $\prod_{p\mid d}2$. In the second, the
range up to $y$ gives $O_P(1/V)$ up to that same loss, and
the expected residual product is
\[
       \prod_{y<p\le z}^{*}(1-(1-v)g_2(p))
                                  \ll_{P,v} (V/L)^{2(1-v)} ,
\]
where the star restricts to good split primes.
The factor $\prod_{p\mid d}2$ is absorbed in \eqref{eq:euler}
with $g(d)=g_0(d)\prod_{p\mid d}2$.

Finally each modulus $d[r,s]\le X^{3\gamma}$ contributes at
most $X^{9\gamma}$ classes. Summing the class errors trivially
over $d,r,s$, using $h(d)\le\tau(d)^{2BK}d^{1/100}$, costs
$O_P(X^{0.81+13\gamma+o(1)})$ in total, uniformly in the
selected primes. This is $o(X/L)$.
\end{proof}

\subsect{Counting arguments rather than incidences}
The following upper bound suffices for Section~\ref{sec:local}.
The exponent is Ford's divisor interval exponent. See
\cite[Theorem~1(v)]{Ford} for integers and
\cite[Theorem~1]{FQ} for irreducible polynomial values when
the lower endpoint of the divisor interval is at most
$X^{1-\delta}$ for fixed $\delta>0$. We need the interval
to cross $X$. The comparison of \cite[Theorem~1.2]{Quad}
with \cite{Ford} gives a further logarithmic factor in this
range. We give the shorter deduction from \eqref{eq:tilt} so
that the count uses the same inputs as the inverse estimate.

\begin{lem}\label{lem:divisor}
Put $u=V/L$, $t=1/\log 2$, $\Delta_0=1-t+t\log t>0$.
With $\ell^2\le V\le(\gamma/10)L$,
\begin{equation}\label{eq:divisor}
 \#\{X\le n\le2X:\exists r\mid P(n),\
                Xe^{-4V}\le r\le Xe^{4V}\}\ll_P X u^{\Delta_0}.
\end{equation}
\end{lem}

\begin{proof}
By \eqref{eq:positive} and \eqref{eq:mertens} the sum of
$t^{\omega_*(P(n))}$ is $O_P(Xu^{1-t})$. Thus arguments with
$\omega_*(P(n))>t\log(1/u)$ already satisfy the bound.

For each remaining argument remove from $r$ the primes
up to $y$, leaving $q$. Write $S_0=S_y^+(P(n))$. We must have
\[
           q\le Xe^{4V},\qquad \log S_0\ge\log(X/q)-4V.
\]
If $q<X^{0.981}$, then $\log S_0\ge0.01L$.
By Lemma~\ref{lem:short} with $G_\Omega=1$ the number of such
arguments is $O_P(Xe^{-\sigma_0/(100u)})$. For larger $q$ apply
\eqref{eq:tilt} on dyadic blocks with $v=t/2$ and $G_\Omega=1$.
On a block $q\sim Q$ the weight $S_0^{\sigma_0/V}$ saves
\[
       \exp\left(-\frac{\sigma_0}{V}(\log(X/(2Q))-4V)_+\right),
          \qquad r_+=\max(r,0).
\]
The sum of these factors is $O(V)$ by geometric summation.
Since $v^{\omega_*}\ge v^{t\log(1/u)}$, this gives
$O_P(Xu^{2-t+t\log(t/2)})$.
The exponent is $\Delta_0$ because $t\log2=1$.
\end{proof}

%% file: arithmetic.tex
\section{The two density terms}\label{sec:arithmetic}

We turn to \eqref{eq:two}. In this and the remaining sections
$C_P\ell^2\le W\le 10^{-6}L$ with $C_P$ sufficiently large,
and $m=P(n)$. We treat the two corrections together. For
$k=2,3$ set
\begin{equation}\label{eq:ak}
      A_k(q)=\sum_{a_1\cdots a_k b^{\,k-2}=q}^{\prime}
                   f(a_1)\mu(a_2)\cdots\mu(a_k)\,B_W(b)^{k-2}.
\end{equation}
Here the prime means that $b$ and its weight are absent if
$k=2$. With the last free argument supplied by $m/q$, the
correction of index $k$ at $m$ is
\begin{equation}\label{eq:correction}
            \sum_{q\mid m} A_k(q) B_W(m/q).
\end{equation}
The weight forces $q\le Xe^{3W}$ for large $X$.
In this section we replace the divisibility test by its
density. Correspondingly $m/q$ in $B_W$ may be real.

\begin{lem}\label{lem:density}
Uniformly in $n$ and for $k=2,3$,
\begin{equation}\label{eq:density}
               \sum_q A_k(q)\frac{\rho(q)}q B_W(m/q)
                                                \ll_{P,\Phi}L^{-2}.
\end{equation}
\end{lem}

\begin{proof}
Let $\chi$ be the primitive quadratic character of the field
of discriminant class $\Delta$, and put
\[
        u=\mu*(\mu\chi),\qquad r_\chi=\mathbf1*\chi .
\]
We have
\begin{equation}\label{eq:pnt}
  \sum_{l\le e^t}\frac{u(l)}l\ll_P e^{-c_P\sqrt t}\quad(t\ge1),
  \qquad
  \sum_{l\le z} r_\chi(l)=L(1,\chi)z+O_P(\sqrt z).
\end{equation}
Use the prime number theorem in M\"obius form at fixed modulus
for $\mu$ and $\mu\chi$, followed by the hyperbola method
and partial summation for the first bound. For the zero-free
region and prime number theorem see \cite[Chapter~5]{IK}. The full harmonic
sum vanishes by the pole of $\zeta$ at one.
For the second use the hyperbola method and bounded partial
sums of $\chi$.

Before inserting any smooth weights, expand
\[
          \rho(q) f(a_1)\mu(a_2)\cdots\mu(a_k)
\]
as a convolution in the individual variables of \eqref{eq:ak}.
Extract $u$ in each signed variable, and $r_\chi$ in the
$b$ variable when present. The remaining multivariable
coefficients $g(\mathbf d)$ satisfy
\begin{equation}\label{eq:absolute}
                \sum_{\mathbf d}
                   |g(\mathbf d)|\Big/\Big(\prod d_i\Big)^{3/4}
                                                     \ll_P1 .
\end{equation}
In fact the first-degree terms at every good prime agree
before and after extraction, because $\rho(p)=1+\chi(p)$
there. The inverse local series of the extracted factors have
coefficients of polynomial growth in the total degree, as
do those of the original series by the prime-power bound on
$\rho$. Terms of degree at least two are summable, and
the finitely many remaining primes cause no difficulty.

Restrict $\prod d_i\le e^{W/10}$. By \eqref{eq:absolute}
and the absolute harmonic sums of the other variables this
costs $O(L^{O(1)}e^{-W/40})$.
Restrict also each extracted variable with coefficient $u(l)$
to $l\le e^{W/10}$. In each omitted tail the dependence of
$B_W(m/q)$ on $l$ has bounded variation. Summing by parts
with \eqref{eq:pnt}, and using absolute harmonic estimates
for all other variables, gives total error
$O_P(L^{O(1)}e^{-c_P'\sqrt W})$. All products are bounded
above by $Xe^{3W}$ before these estimates, and $C_P$ can be
chosen to make these errors $O_P(L^{-2})$.

For $k=2$ the last weight is now identically one and the
first bound in \eqref{eq:pnt} suffices again. For $k=3$ write
$d$ for the actual product of the three signed variables and
$b=vj$ where $v$ is from the correction $g$ and $j$ has
coefficient $r_\chi(j)$. Thus $dv\le e^{4W/10}$. We need
\[
            \sum_j \frac{r_\chi(j)}j B_W(vj) B_W(m/(dvj)).
\]
The lower bound $vj>Xe^{-2W}$ and \eqref{eq:pnt} give, by
partial summation, the corresponding integral with density
$L(1,\chi)$ and an error $O_P(X^{-0.4})$. With
$B_0=1-\Phi$ and $R=(2L-\log m+\log d)/W<1$, the integral is
\begin{equation}\label{eq:linear}
      L(1,\chi)W\int_\R B_0(t)B_0(R-t)\dd t
       =L(1,\chi)W\left(2-R+2\int_1^2 B_0(t)\dd t\right).
\end{equation}
Here $t=(L-\log(vj))/W$. The two transitions are disjoint,
with a common interval of value one of length $2-R$. In
particular \eqref{eq:linear} is affine in the sum of the three
logarithms. In every monomial at least two extracted $u$ sums
are left with no logarithmic weight, so \eqref{eq:pnt} yields
the required bound.
\end{proof}

%% file: bilinear.tex
\section{Products with a prime of intermediate size}\label{sec:bilinear}

Write
\[
        \cE_n(q)=\ind_{q\mid P(n)}-\rho(q)/q .
\]
Our input on roots is the following special case of
\cite[Theorem~2.1]{Sectors}. We quote the estimate explicitly
because the short variable there may have common factors
with the long one. Grimmelt and Merikoski
\cite[Theorem~1.5]{GQ} give a related power range for
$an^2+h_0$ with varying positive squarefree $h_0$, bounded
coefficients and a short variable supported on squarefree
integers.

\subsect{Input on quadratic roots}
Suppose $1\le M,D\le Y$, $MD\ge Y$, $T=MD^4/Y^2\le1$.
For any interval $\cI\subset[-C Y,C Y]$ and weights
$|\alpha_m|\le\tau(m)^h$, $|\beta_d|\le\tau(d)^h$, one has
\begin{equation}\label{eq:ii}
  \abs{\sum_{m\sim M,d\sim D}\alpha_m\beta_d
             \sum_{n\in\cI}\cE_n(md)}
     \ll_{C,P,h} (\log(2Y))^{O_h(1)}
                \left(\sqrt{MY}+Y T^{1/8}\right).
\end{equation}
In the notation of \cite{Sectors} take each root coefficient
constant on the roots of its modulus. This is the only
bilinear result on polynomial values used here.

\subsect{Interval restrictions and periodicity}
An extra restriction on $md$ to any interval costs $O(L)$
on boxes of polynomial size in $X$. For a single comparison
$m\le U/d$, rank the values of $m$ and the thresholds $U/d$
in one ordered list, with ties ordered to encode the endpoint.
Their rank difference lies in $[-N,N]$ for $N$ the length
of the list. On the cyclic group of order $2N+1$ expand
the indicator of the required half of this interval.
The absolute sum of the coefficients is $O(\log(2N))$
by the geometric sum bound. The two phases separate in $m,d$.
Subtract two comparisons for an interval.

\begin{lem}\label{lem:periodic}
Fix $A_1,B_1,h>0$. Suppose
\begin{equation}\label{eq:ranges}
       XL^{-B_1}/4\le MD\le Xe^{3W},\qquad
       e^{6W}/2\le D\le X^{1/1000}.
\end{equation}
With coefficients as in \eqref{eq:ii}, with an arbitrary
interval restriction on $md$ and an arbitrary subinterval of
$[X,2X]$ for the $n$ sum, the left hand side of \eqref{eq:ii}
is $O_{P,A_1,B_1,h}(XL^{-A_1})$.
\end{lem}

\begin{proof}
Put $N=MD$. For $N\ge X$ take $Y=X$ in \eqref{eq:ii}.
We have $M\le2Xe^{-3W}$ and
$MD^4/X^2\le X^{-1+3/1000}e^{3W}$.
This proves the claim in this range.

For $N<X$ use $Y=N$. Here $M/Y=1/D$ and $T=D^3/N$,
so there is room for any fixed power of $L$. It remains to
make the interval of summation have size and location
$O(N)$. Write the interval sum as a difference of two prefixes
with integer endpoints $u\in[X-1,2X]$. For $q=md$,
$\cE_n(q)$ has period $q$ and sum zero over a period. The
prefix from 1 to $u$ therefore equals that to
$u-\lfloor u/q\rfloor q$. Split $q$ by the value of
$\lfloor u/q\rfloor$ and then split this last endpoint into
intervals of length $N L^{-E}$ with $E$ fixed sufficiently
large. Each pair of conditions defines an interval in $q$.
There are $O(L^{B_1+E})$ pieces. For each, the lower endpoint
in the last partition gives one fixed prefix within $[0,4N]$,
to which \eqref{eq:ii} applies.

To bound the cost of rounding, translate the omitted short
interval back by $\lfloor u/q\rfloor q$. For each $q$ it is
contained in the \emph{same} interval of length $NL^{-E}+2$
ending at $u$. Summing before splitting into pieces, the
incidences are bounded by a fixed divisor moment of $P(n)$
on this interval. By Cauchy's inequality and
Lemma~\ref{lem:positive} on the full dyad this costs
$O(X L^{-E/2+O_h(1)})$.
Adjacent dyads can be included at endpoints. The density cost
is $O(X L^{-E+O_h(1)})$ by a harmonic divisor bound.
Choosing $E$ proves the assertion.
\end{proof}

\subsect{Choosing the prime}
Call a prime available if
\begin{equation}\label{eq:mark}
                  e^{6W}<p\le X^{1/1000}.
\end{equation}
Write $\nu(q)$ for the number of distinct such divisors of $q$.

\begin{lem}\label{lem:marked}
For either $k$ of \eqref{eq:ak},
\begin{equation}\label{eq:marked}
     \sum_{n\in I}\sum_{\nu(q)>0}
              A_k(q) B_W(P(n)/q)\cE_n(q)\ll_{P,\Phi} X L^{-2}.
\end{equation}
\end{lem}

\begin{proof}
For $q<XL^{-B_1}$ the progression count costs
$O(\rho(q))$ for each $q$, since the smooth weight has bounded
variation on $I$. Hence the bound holds there for $B_1$ large,
even on any subset of moduli, as $|A_k(q)|\le\tau(q)^{O(1)}$.
The same is true with an extra smooth bounded factor in $q$.

We may discard $q$ divisible by the square of any available
prime, at a cost smaller than $X$ times any fixed negative
power of $L$. On the incidence side the number of affected
arguments is
\[
               \ll_P X e^{-6W}+X^{1/1000}
\]
by progression counting. Use Cauchy's inequality and the
divisor moments to include all multiplicities. On the density
side sum a fixed divisor power against $1/q$, writing $q=p^2 t$
and summing $1/p^2$. Both estimates allow further divisor powers.

Now write $q=pm$, averaging the choice of $p$ over the available
primes. On our retained moduli the denominator is $1+\nu(m)$.
The prime $p$ is assigned either to a signed variable, giving
a factor $-1$, or at $k=3$ to $b$. It occurs in exactly one
place since $p\nmid m$. After this assignment we may sum over
all $p,m$ in the indicated ranges with the same formula
including the denominator, since the newly included terms
are bounded by divisor powers on the discarded moduli.

We explain the separation of the smooth weights. For
$XL^{-B_1}\le q\le Xe^{3W}$ the argument of $B_0=1-\Phi$
in $B_W(P(n)/q)$ is $(L+\log q-\log P(n))/W$, in a fixed
bounded interval. The fixed compact extension of $B_0$ can
be chosen equal to it throughout $[-6,6]$, supported in
$[-7,2]$. It also works for $B_W(b)$, since $b\le q$ and its
weight is zero for $b\le Xe^{-2W}$. Fourier inversion gives
phases on $p$, the factors of $m$ and $P(n)$. For fixed
frequencies the summed coefficients on $m$ are bounded by
$\tau(m)^{O(1)}$. The phase on $P(n)$ has variation
$O_P(1+|\xi|)$ on $I$ for frequency $\xi$, which is harmless
after partial summation and integration. Each dyadic box
meets \eqref{eq:ranges}, and the interval in $q$ is admitted
in Lemma~\ref{lem:periodic}. Choose $A_1$ large enough to
sum over the $O(L^2)$ boxes. This proves \eqref{eq:marked}.
\end{proof}

%% file: tails.tex
\section{The remaining correction terms}\label{sec:tails}

It remains to estimate
\begin{equation}\label{eq:unmarked}
       \sum_{n\in I}\sum_{\nu(q)=0}
                A_k(q)B_W(P(n)/q)\cE_n(q)
                              \ll_{P,\Phi} X W/L
\end{equation}
for $k=2,3$. Here the cancellation within a single prime
power matters. Even a small power of $\log X$ lost on the
small primes would spoil the use of fixed exponents in
Theorem~\ref{th:quad}.

\subsect{Localizing before removing the centring}
In \eqref{eq:unmarked} insert a smooth cutoff in
$\log(q/X)/W$, equal to one on $[-1,3]$ and zero outside
$[-2,4]$. The change above $Xe^{3W}$ is zero. Below $Xe^{-W}$
the cost is $O(X/L^2)$ by progression counting as in
Lemma~\ref{lem:marked}, since $W\ge C_P\ell^2$.
Only now do we separate the incidence and density terms.

Take $V=6W$, $y=e^V$ and $Z_1=X^{1/1000}$.
Write $q=rs$ with $P^-(r)>Z_1$ and $s$ supported on
primes up to $y$. For an incidence $r\mid P(n)$ put
$S_0=S_y^+(P(n)/r)$. The condition left on $s$ is precisely
$s\mid S_0$. On the density side use independent nonnegative
integer variables $e_p$, $p\le y$, with
\[
           \Prob(e_p\ge a)=\rho(p^a)/p^a\quad(a\ge1),
             \qquad S_0=\prod_{p\le y}p^{e_p}.
\]
These are tails because the roots at the next power reduce
to roots at the preceding one. The probability of $s\mid S_0$
is $\rho(s)/s$, so the remaining outer weight is $\rho(r)/r$.
In both sums retain the necessary conditions
\begin{equation}\label{eq:necessary}
           r\le Xe^{4W},\qquad \log S_0\ge\log(X/r)-2W.
\end{equation}
If they fail, the whole inner sum is zero.

\subsect{Assigning the small powers}
For a fixed $r$ the number of assignments of its prime
powers to the variables in \eqref{eq:ak} is bounded by an
absolute constant, since each prime exceeds $Z_1$.
Fix one such assignment. Invert the smooth cutoff and $B_W$
weights by Fourier inversion. The extensions from the proof
of Lemma~\ref{lem:marked} remain valid for
$Xe^{-2W}\le q\le Xe^{4W}$. After inversion the small powers
can be assigned freely, with any unused part of $S_0$ going
into the last free argument. On the density side this last
statement just means that $s$ need only divide $S_0$.
This is why we retained \eqref{eq:necessary} \emph{outside}
the inversion and left the cutoff on $q$ inside.

Take $\Omega$ to be one plus the sum of absolute values of
the frequencies. For $p\parallel S_0$ there are $k$ negative
terms for assignment to a signed variable, $k-2$ positive
terms for a free variable of $q$, and the term one for no
assignment. At zero frequency the sum is
\[
                            1-k+(k-2)=-1.
\]
At general frequencies each assignment changes the phase
by $O(\Omega\log p/W)$, so the modulus is at most
$1+C\min(1,\Omega\log p/V)$ for an absolute $C$.
For $p^l\parallel S_0$ with $l\ge2$ the number of assignments
is at most $(l+1)^4$. Thus $G_\Omega(S_0)$ from \eqref{eq:g}
with one sufficiently large absolute $B$ majorizes the
product of the local sums in modulus. No upper truncation
of $S_0$ has been made.

\subsect{Incidences}
For $r\sim Q$ with $Q\ge X^{0.98}$, by
\eqref{eq:necessary} and \eqref{eq:rough} the total bound
at fixed frequencies is
\begin{equation}\label{eq:block}
    \ll \frac X L(1+\Omega)^{O(1)}
       \exp\left(-\frac{\sigma_0}{V}
                 (\log(X/(2Q))-2W)_+\right).
\end{equation}
Indeed $P^-(r)>Z_1>z$ and $V=6W\le\gamma L/10$ as required
there. There are $O(W)$ blocks in weighted sum by a
geometric progression. For $r\le2X^{0.98}$ the number of
possible $r$ per $n$ is bounded even when we include $r=1$,
since these divisors have no prime below $Z_1$.
The small part $S_0$ is the same for all of them.
Now \eqref{eq:necessary} gives $\log S_0\ge0.01L$.
Lemma~\ref{lem:short} bounds the contribution by
\[
          \ll X(1+\Omega)^{O(1)}e^{-\sigma_0 L/(100V)}
                              \ll X(W/L)(1+\Omega)^{O(1)} .
\]

\subsect{Densities}
In the independent law one has
\[
 \EE S_0^{\sigma_0/V}G_\Omega(S_0)
       \le \EE D_\Omega(S_0)^K
       =\sum_d h(d)\rho(d)/d\ll_P(1+\Omega)^{O(1)}
\]
by \eqref{eq:euler}. For $r>1$ and $2Q\le 2Xe^{4W}$,
\[
           \sum_{\substack{r\sim Q,\ r>1\\P^-(r)>Z_1}}
                             \frac{\rho(r)}r\ll_P\frac1L.
\]
To see this write $r=pl$ with $p>Z_1$. For each $l$ the
reciprocals of the possible primes sum to $O(1/L)$ by
Chebyshev's bound on the dyadic interval. The root counts
are bounded absolutely in terms of $P$ here, and
$\sum_l1/l\ll1$ over the remaining products, by the bounded
sum of reciprocals of primes in $(Z_1,2Xe^{4W}]$ and the
bounded number of factors. Thus \eqref{eq:block} also
applies on the density side for $r>1$. For $r=1$ the
exponential bound on the small part suffices by itself.

All transforms in this calculation are of fixed smooth
functions of compact support. Integrating their absolute
values against the polynomial bounds in $\Omega$ proves
\eqref{eq:unmarked}. Together with the two
Lemmas~\ref{lem:density} and \ref{lem:marked} this shows
that both corrections in \eqref{eq:two} sum to $O(X W/L)$.
It proves Theorem~\ref{th:inverse} and completes the proof
of the quadratic reduction.

\subsect{The remaining sign problem}
In the example $n^2+1=d p_1\cdots p_j$ the condition
$d\mid n^2+1$ can be counted in progressions throughout
the support of \eqref{eq:test}. A proof of cancellation of
$\lambda(d)$ for the tests of Corollary~\ref{cor:boxes} must
also account for the simultaneous prime restrictions on
$(n^2+1)/d$. In particular the independent law of the small
primes used in Section~\ref{sec:lists} only provided a
positive upper bound. Replacing the signed conditional sum
by that law would require a further argument.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical research, proofs, writing, literature searches,
code and internal reviews. The proofs are proposed arguments.
No part is claimed to have been verified and understood by a human.
The accompanying file \texttt{Cofactor.lean} checks the support
and inverse identities behind \eqref{eq:two} and \eqref{eq:hb},
including the expansion at depth three. The script
\texttt{cofactor\_checks.py} tests finite instances of the
algebraic, list and local sieve calculations. The estimates
on polynomial values are proved here in writing.